\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage{qgc}
\usepackage{qgc-notation}
\usepackage{slashed}
\hypersetup{
  pdftitle={What the Graviton Pole Leaves Behind: Absorption and the Gravitational Form Factor},
  pdfsubject={A relation at fixed momentum transfer between the absorptive part of graviton scattering by a particle and the gravitational form factor of the particle},
  pdfkeywords={graviton scattering, absorption, gravitational form factor, dispersion relation, graviton pole, sum rule, Regge behaviour}
}
\newcommand{\Imag}{\operatorname{Im}}
\title{What the Graviton Pole Leaves Behind:\\Absorption and the Gravitational Form Factor}
\author{\qgcauthor}
\date{January 3, 2027}

\begin{document}
\maketitle
\begin{abstract}
Graviton exchange gives a scattering amplitude a pole at zero momentum transfer, and dispersion relations
with gravity depend on what this pole leaves behind. We show that, for a graviton
scattered by a stable particle without change of helicity, the remainder is what the particle absorbs. The
gravitational form factor $A(t)$ records how the particle's energy is spread in space, and is one for a point. To first order in Newton's constant,
the absorptive part of the amplitude at momentum transfer $t$, integrated over the energy with a known weight, equals the departure of $A(t)$ from
one, times $8\pi G/t$. At low energy the graviton sees only the mass, at high energy
it is deflected by the particle's extended field, and an analytic amplitude can change from one to the other only by
absorption. The derivation, for spin $0$ and $1/2$, assumes that the amplitude is analytic and, once graviton exchange is subtracted, grows more slowly
than the square of the energy. In a scalar and a Yukawa theory both sides agree at lowest order. If gravity weakens at far higher
energies, all absorption together adds up to the pole itself, and the particle supplies the fraction $1-A(t)$.
\end{abstract}
\section{What is left of the pole}
\label{sec:twoends}

When two bodies exchange a graviton their scattering amplitude has a pole at zero momentum transfer, $t=0$: it is
infinite in the forward direction. It is there that dispersion relations would be most useful. They express an amplitude by the absorption at all energies, and
in that direction the absorption is a cross-section, hence positive. Causality and unitarity bound
theories at low energy in this way. With gravity the pole has to be removed first. What it leaves
behind is finite, and the sign of a
bound can depend on it~\cite{Alberte2022,NoumiTokuda2021,CaronHuotTokuda2024}. What is this remainder?

When matter is scattered by matter the remainder cannot be isolated. It multiplies the square of the energy, and so
does an unknown coefficient of the theory at low energy. The part of the remainder that comes from loops of light particles has
been computed~\cite{NoumiTokuda2021,CaronHuotTokuda2024,Loc2025}. When a graviton is scattered by a particle of spin $0$ or $1/2$
and keeps its helicity the remainder stands alone, because the unknown
coefficients then begin with the fourth power of the energy. But there it has been left as an unknown of the theory at high energy~\cite{Alberte2022}.
% style-claim
We show, to first order in Newton's constant and under two assumptions, that it is what the particle absorbs.

Consider the two ends of the energy scale. A graviton of low energy meets the particle as a point with a mass. A
graviton of very high energy passes it almost undeflected, turned through a small angle by the exchange of a second
graviton, and this one sees how the energy of the particle is spread in space. At both ends the amplitude is proportional to
the square of the energy. With this square and a known factor of the angle
divided out it is a constant times $1/t$ at the soft end and the same constant times $A(t)/t$ at the hard end, where the gravitational form factor $A(t)$ is the measure of the spread and is one at $t=0$. Both ends have the same pole, and it cancels in their difference. The two ends belong to one analytic function of the energy, and such a function
can pass from one value to the other only through what lies on its cuts, which is absorption (Figure~\ref{fig:ends}). A particle without
structure has $A=1$ and absorbs nothing.

\begin{figure}[h!]
\centering
\includegraphics[width=0.62\textwidth]{fig-ends}
\caption{From the mass to the form factor. The amplitude $F$ of a graviton on a particle, divided by the amplitude $F_B$ of
a particle without structure. The particle is a scalar that can emit another of the same mass $m$
(Section~\ref{sec:theories}), and $t=-m^2/2$. The energy variable $\nu$ is given an imaginary value, where the amplitude has
no singularities. The curve is computed from the absorption alone, the lower line from the graphs of the form factor.}
\label{fig:ends}
\end{figure}

For a stable particle of spin $0$ the difference of the two ends is
\begin{equation}
  \frac{2}{\pi}\int_{\nu_{\rm th}}^{\infty}d\nu\,\nu\,\Imag F(\nu,t)=8\pi G\,\frac{A(t)-1}{t}.
  \tag{S}\label{eq:S}
\end{equation}
The absorption, summed over the energy at fixed $t<0$, makes up the difference between the mass and the form factor. The
variable $\nu=(s-u)/2$, in the usual invariants, measures the energy, and absorption begins at $\nu_{\rm th}$. The function
$F$ is the amplitude for scattering without change of helicity, divided by a known kinematic factor, Eq.~\eqref{eq:F}, and
its imaginary part is a sum over everything the particle can turn into when it absorbs the graviton. For spin $1/2$ there
are two such relations.

One assumption is analyticity at fixed $t$. The other is the decisive one. When the exchange of the second graviton is
set aside, the response of the matter that is left has to grow more slowly than $\nu^2$. At second order in the coupling of a scalar
theory we can see that it does. There, and in a Yukawa theory, we have computed the two sides of \eqref{eq:S}
separately, and they agree. For a heavy charge, whose total cross-section is infinite, the relation holds exactly. As $t\to0$ the relation becomes the rule of Mohsenvand~\cite{Mohsenvand2026fronts} for the
cross-section of a body at rest.

The relation also says to whom the pole belongs. If gravity weakens at high energy, as in string theory, all absorption together is the pole itself~\cite{Alberte2022,HaringZhiboedov2024}. If this happens only far
above the particle's own absorption, the particle supplies the fraction $1-A(t)$, and gravity the rest.

\section{The soft end knows the mass, the hard end the form factor}
\label{sec:ends}

We consider a graviton of momentum $k$ and helicity $+2$ that meets a particle of spin $0$, mass $m$ and
momentum $p$, and leaves with momentum $k'$ and the same helicity, the particle leaving with $p'$. We set
$\hbar=c=1$, use the metric $(+,-,-,-)$ and write $\kappa^2=32\pi G$. With $s=(p+k)^2$, $t=(k-k')^2\le0$
and $u=2m^2-s-t$, the variable $\nu=(s-u)/2=s-m^2+t/2$ changes sign when the $s$ and $u$ channels are
exchanged. The amplitude $M$ is taken to first order in $G$, with the matter treated exactly. At this order no graviton runs in a loop and none is among the products of
absorption. The next order is no longer small when $G(s-m^2)$ reaches one, and the integrals to infinite energy below are to be read as
coefficients of $G$.

Conservation of angular momentum forces $M$ to vanish in the backward direction, as the fourth power of
$\cos(\theta/2)$ in the centre-of-mass frame. We take this zero out and write
\begin{equation}
  M=(m^4-su)^2\,F(\nu,t),\qquad m^4-su=\nu^2+m^2t-\tfrac14t^2 .
  \label{eq:F}
\end{equation}
The factor is the modulus of the spinor product $\langle k'|p|k]^4$ that carries the helicities, and in
the centre-of-mass frame it equals $(s-m^2)^4\cos^4(\theta/2)$. The function $F$ that remains has no
kinematic singularity. For $m^4-su$ is itself a product, $\langle k'|p|k]\,\langle k|p|k']$, and a singularity of $F$ at its zeros
would appear also where only the second factor vanishes, at complex momenta at which $M$ is regular. Crossing
makes $F$ even in $\nu$.

The matrix elements of the stress tensor between states of the particle define two form factors,
\begin{equation}
  \langle p'|T^{\mu\nu}|p\rangle=2P^\mu P^\nu A(t)
  +\tfrac12\bigl(\Delta^\mu\Delta^\nu-\eta^{\mu\nu}\Delta^2\bigr)D(t),
  \qquad P=\tfrac12(p+p'),\quad\Delta=p'-p ,
  \label{eq:ff}
\end{equation}
with $t=\Delta^2$ and $A(0)=1$, which says that the particle carries the momentum $p$.

At low energy the amplitude is governed by its poles at $s=m^2$ and $u=m^2$. Their residues are products
of couplings of a graviton to the particle on its mass shell, and for spin $0$ such a coupling contains
$\kappa$ and $m$ only. The poles therefore sum to
\begin{equation}
  F_B=\frac{\kappa^2}{4\,t\,(s-m^2)(u-m^2)}=\frac{\kappa^2}{4\,t\,\bigl(\tfrac14t^2-\nu^2\bigr)} ,
  \label{eq:born}
\end{equation}
which is the whole amplitude of a particle without structure. It contains the graviton pole at $t=0$
already, and at high energy it behaves as $\nu^2F_B\to-\kappa^2/4t$.

At high energy and fixed $t$ one graph grows as $\nu^2$ whatever the matter is made of: the one in
which a graviton is exchanged between the scattered graviton and the particle. The exchanged graviton is
off its mass shell and meets the full vertex \eqref{eq:ff}, so that this graph gives
\begin{equation}
  \nu^2F_{\rm ex}\;\to\;-\frac{\kappa^2A(t)}{4\,t}\qquad(\nu\to\infty).
  \label{eq:hard}
\end{equation}
This is the behaviour of $F_B$ with $A(t)$ in the place of one. The form factor $D$ does not appear, because its tensor is contracted with
the momentum transfer and contributes to $M$ without any power of $\nu$.

What is left of the amplitude when the exchange graph is removed is the response of the matter to two
gravitons. We call it $F_{\rm mat}=F-F_{\rm ex}$. The division depends on the gauge, and we make it in the one in which the polarization of each graviton is orthogonal to the momentum of the particle it meets,
$\epsilon\cdot p=\epsilon'\cdot p'=0$. Whether \eqref{eq:hard} is the behaviour of the full
amplitude depends on this part, and here lies the decisive assumption: at fixed $t<0$,
\begin{equation}
  \nu^2F_{\rm mat}(\nu,t)\to0\qquad(|\nu|\to\infty)
  \tag{H}\label{eq:H2}
\end{equation}
in every direction of the complex plane. In the language of Regge theory the matter may exchange nothing
of spin two or higher with the graviton and may have no fixed pole at $J=2$. We do not know a general argument
for this. Section~\ref{sec:theories} gives one for a scalar theory at second order in the coupling, and Section~\ref{sec:matter} shows two cases in
which it fails.

\section{Their difference is absorption}
\label{sec:absorption}

The other assumption is that at fixed $t<0$ the function $F$ is analytic in $\nu$ apart from the
poles of Eq.~\eqref{eq:born} and the cuts that begin at the thresholds of the $s$ and $u$ channels, and
that it is bounded by a power of $\nu$. Since $F$ falls as $\nu^{-2}$ by Eqs.~\eqref{eq:hard} and
\eqref{eq:H2}, it obeys a dispersion relation without subtraction,
\begin{equation}
  F(\nu,t)=F_B(\nu,t)+\frac{2}{\pi}\int_{\nu_{\rm th}}^{\infty}d\nu'\,
  \frac{\nu'\,\Imag F(\nu',t)}{\nu'^2-\nu^2} ,
  \label{eq:disp}
\end{equation}
in which the two cuts have been folded together by crossing. Gross and Jackiw~\cite{GrossJackiw1968} wrote
unsubtracted relations for the helicity amplitudes of this process and read them at the soft end. We read
Eq.~\eqref{eq:disp} at the hard end. Multiply it by $\nu^2$ and let $\nu$ go to infinity away from the
real axis. The left side tends to $-\kappa^2A(t)/4t$, the pole term to $-\kappa^2/4t$, and the integral to
minus the first moment of $\Imag F$. The difference is the relation \eqref{eq:S}, since $\kappa^2/4=8\pi G$. It has a forerunner in electrodynamics. Cabibbo and
Radicati~\cite{CabibboRadicati1966} connected the charge radius and the magnetic moment of the nucleon with the absorption of photons that carry
isospin, and the commutator of two currents has there the place that the exchange of the graviton has here. Commutators of the
energy-momentum tensor were studied soon after. Genz and Katz~\cite{GenzKatz1971} inferred from them that the
gravitational form factors of the pion and the kaon have the same slope at $t=0$, and Gatto and
Sartori~\cite{GattoSartori1973} discussed the sum rules they give for the scattering of virtual gravitons.

The relation \eqref{eq:S} follows as well from Cauchy's theorem for $\nu\,[F-F_B]$ on a large circle, and this is why
\eqref{eq:H2} is required in all directions.

At $t<0$ the quantity $\Imag F$ is not a cross-section. It is a sum of products of two absorption amplitudes for gravitons
of different direction, and no theorem makes it positive. At the lowest energies the two directions are not even
real, since the scattering angle is real only for $(s-m^2)^2\ge-ts$, and there $\Imag F$ is defined by continuation in the
angle. The integral begins at the lightest state the particle can turn into. If that state has mass $m+\mu$, then
$\nu_{\rm th}=\mu(2m+\mu)+t/2$. For $-t>2\mu(2m+\mu)$ the cuts of the two channels overlap, and $\Imag F$ means the absorptive part of the
$s$ channel alone, without the poles.

Without the assumption \eqref{eq:H2} the relation acquires one more term. If the matter part tends to a fixed
pole, $\nu^2F_{\rm mat}\to a(t)$, the same steps give
\begin{equation}
  \frac{2}{\pi}\int_{\nu_{\rm th}}^{\infty}d\nu\,\nu\,\Imag F(\nu,t)
  =\frac{\kappa^2}{4}\,\frac{A(t)-1}{t}-a(t).
  \label{eq:a}
\end{equation}
The new term is a response of the matter that grows like $\nu^2$ and is real: it does not absorb.

\section{Forward, the relation is a rule for the cross-section}
\label{sec:forward}

At $t=0$ the kinematic factor is $\nu^4$ and the optical theorem gives $\Imag M=\nu\,\sigma$, with
$\sigma$ the total cross-section of the particle for a graviton of energy $\omega=\nu/2m$ in its rest
frame. To first order in $G$ all of $\sigma$ is absorption. With $\Imag F=\sigma/\nu^3$ the relation
\eqref{eq:S} becomes
\begin{equation}
  \int_{\omega_{\rm th}}^{\infty}\frac{\sigma(\omega)}{\omega^2}\,d\omega=8\pi^2G\,m\,A'(0),
  \label{eq:forward}
\end{equation}
with a factor $1/c^3$ on the right in ordinary units. The absorption of a particle, summed over all
frequencies with the weight $1/\omega^2$, is its mass times the slope of its form factor. This needs more than
\eqref{eq:S}: the slope must exist, and the limit $t\to0$ must be allowed under the integral.

This is the rule of Mohsenvand~\cite{Mohsenvand2026fronts}, read for a particle. It is derived there for a localized body of minimally coupled test matter struck by an
impulsive wave. Let each part of the null energy that crosses the front be multiplied by $b^2$, the square of its distance from the axis of the wave. For a body symmetric about this axis the
integral on the left is then $2\pi^2G$ times the sum. For a particle the sum is $m\langle b^2\rangle$, where the average is taken with the density whose Fourier transform in the
transverse plane is $A(-q^2)$~\cite{FreeseMiller2021}. Hence $A'(0)=\langle b^2\rangle/4$, and the two
statements are one. That derivation does not pass through a dispersion relation and does not need
\eqref{eq:H2}. It needs the matter to be minimally coupled, and Section~\ref{sec:matter} will meet the same
condition from our side.

Both sides of Eq.~\eqref{eq:forward} are positive, each for its own reason: the left because it is a
cross-section, the right because in matter that obeys the averaged null energy condition the energy along a complete ray cannot be
negative~\cite{Faulkner2016,Hartman2017}, so that the density is nowhere negative. Such a density has
$A(t)\le1$ for all $t<0$, and the right side of \eqref{eq:S} then stays positive where its left side is no
longer made of cross-sections.

\section{Two theories in which both sides can be computed}
\label{sec:theories}

The smallest theory in which a particle has structure is a scalar $\Phi$ of mass $m$ that can emit a
neutral scalar $\phi$ of mass $\mu$ through the coupling $-g\,\Phi^\dagger\Phi\,\phi$, both fields
minimally coupled to gravity. To second order in $g$ the two sides of \eqref{eq:S} come from graphs that
have nothing in common. On the left the graviton is absorbed in the reaction
$\text{graviton}+\Phi\to\Phi+\phi$, at tree level, and $\Imag F$ is the product of two such amplitudes
summed over the final states. On the right the form factor comes from two triangle graphs, in which the
graviton meets the $\Phi$ or the $\phi$ inside the loop (Appendix~\ref{app:theories}). In the forward direction the right side is fixed by the slope
\begin{equation}
  A'(0)=\frac{g^2}{96\pi^2}\int_0^1dx\,\frac{x^2(1-x)^2}{\bigl[(1-x)^2m^2+x\mu^2\bigr]^2} ,
  \label{eq:slope}
\end{equation}
which is positive, and grows as $\mu$ becomes small and the cloud of $\phi$ around the particle wide.

Figure~\ref{fig:relation} shows the right side of \eqref{eq:S} as a function of $t$ for three values of
$\mu/m$, with the left side marked on it at several points. The two agree to the accuracy of the
integrations, which is twelve digits or more. Table~\ref{tab:values} gives the values. The agreement needs the graviton to
couple to everything that carries energy. If it is kept from the $\phi$, the left side drops to $0.28$ of
the right at $t=0$ and to $0.25$ at $t=-2m^2$, for $\mu=m$.

\begin{figure}[t]
\centering
\includegraphics[width=0.66\textwidth]{fig-relation}
\caption{The relation \eqref{eq:S} in the scalar theory of Section~\ref{sec:theories}, for three masses
$\mu$ of the emitted particle. Curves: the right side, $[A(t)-1]/t$ from the triangle graphs, in units of
its value $A'(0)$ at $t=0$. Circles: the left side, the absorption integral, in the same units. The
abscissa ends where the cuts of the two channels meet.}
\label{fig:relation}
\end{figure}

That \eqref{eq:H2} holds in this theory at second order in $g$ can be seen from the graphs. In the gauge of Section~\ref{sec:ends} a graviton
meets a scalar line of momentum $l$ with the factor $(\epsilon\cdot l)^2$, or meets the matter at one point together with the other graviton, and the momenta of
the gravitons enter the numerators only through $t$. The products of the polarizations with the external momenta and with each
other stay bounded as $\nu$ grows at fixed $t$, and the loop integrals that remain grow at most logarithmically. The graphs of the matter therefore grow no faster than powers of
$\ln\nu$, where \eqref{eq:H2} allows anything slower than $\nu^2$.

A particle of spin $1/2$ has one more form factor. Its stress tensor has the matrix elements
\begin{equation}
  \langle p'|T^{\mu\nu}|p\rangle=\bar u(p')\Bigl[A(t)\,\gamma^{(\mu}P^{\nu)}
  +B(t)\,\frac{P^{(\mu}i\sigma^{\nu)\alpha}\Delta_\alpha}{2m}
  +D(t)\,\frac{\Delta^\mu\Delta^\nu-\eta^{\mu\nu}\Delta^2}{4m}\Bigr]u(p),
  \label{eq:ffhalf}
\end{equation}
where the brackets on the indices symmetrize with weight one half, $A(0)=1$ and $B(0)=0$. The amplitude
without change of the graviton's helicity is now a matrix between the spinors with three invariant parts. One of them changes sign with the helicity and drops out of
the mean over the two helicities. We leave it aside. The other two we take as traces, $S_1$ odd in $\nu$ and
$S_2$ even, defined in Appendix~\ref{app:spin}. The argument of Sections~\ref{sec:ends} and~\ref{sec:absorption} goes through for
each, with \eqref{eq:H2} assumed for each, and gives
\begin{equation}
  \frac{2}{\pi}\int d\nu\,\Imag S_1=\frac{\kappa^2}{2}\,\frac{A(t)-1}{t},\qquad
  \frac{2}{\pi}\int d\nu\,\nu\,\Imag S_2=\kappa^2m\,\frac{A(t)+tB(t)/4m^2-1}{t} .
  \label{eq:Shalf}
\end{equation}
Absorption away from the forward direction therefore gives $A$ and $B$ separately. At $t=0$ both relations
turn into the rule \eqref{eq:forward}. In the Yukawa theory $-g\,\bar\psi\psi\,\phi$, to second order in $g$, the two sides again agree (Table~\ref{tab:yukawa}), at three values of $t$ for which all
the scattering angles in the integral are real. Here we have not argued for \eqref{eq:H2} from the graphs. But a fixed pole would show itself, by
Eq.~\eqref{eq:a}, as a difference between the two sides, and at these values there is none.

\section{A charge, whose form factor has a cusp}
\label{sec:charge}

A charged particle carries its Coulomb field with it, and the energy of that field reaches to infinity.
Its density falls as the inverse fourth power of the distance, so that the mean square radius
$\langle b^2\rangle$ diverges linearly and the form factor has a cusp at $t=0$. For a heavy particle of
charge $e$, to first order in $\alpha=e^2/4\pi$,
\begin{equation}
  A(t)-1=-\frac{3\pi}{16}\,\alpha\,\frac{\sqrt{-t}}{m} ,
  \label{eq:cusp}
\end{equation}
which follows from the Fourier transform of the classical stress tensor of the field and is the classical
term in the form factor computed by Donoghue, Holstein, Garbrecht and Konstandin~\cite{Donoghue2002}. The
forward rule \eqref{eq:forward} has nothing to say here. Its right side is infinite, and on its left
the cross-section diverges: the graviton turns into a photon in the Coulomb field, and since the field
has infinite range the conversion diverges logarithmically at small angles.

At $t<0$ both sides of \eqref{eq:S} are finite. The photon has no mass, so that the two cuts overlap at every $t<0$, but
only at energies below $|t|/4m$, and in the limit of a heavy charge, to which we keep, this stretch shrinks to nothing beside
the energies of order $\sqrt{-t}$ that matter. The right side is
\begin{equation}
  \frac{\kappa^2}{4}\,\frac{A(t)-1}{t}=\frac{3\pi\,\alpha\,\kappa^2}{64\,m\sqrt{-t}} ,
  \label{eq:chargeS}
\end{equation}
and the left side follows from the conversion of the graviton into a photon. In the field of a charge at rest a graviton of
direction $\mathbf{k}$ and polarization $\epsilon$ becomes a photon of direction $\mathbf{n}$ and polarization $\eta$ with an amplitude
proportional to $(\epsilon\cdot\mathbf{n})(\epsilon\cdot \eta^*)/(1-\mathbf{k}\cdot\mathbf{n})$. The absorptive part is made of the overlap of two such
amplitudes,
\begin{equation}
  I(\theta)=\int d\Omega_{\mathbf{n}}\sum_\eta
  \frac{(\epsilon\cdot\mathbf{n})(\epsilon\cdot \eta^*)}{1-\mathbf{k}\cdot\mathbf{n}}\,
  \biggl[\frac{(\epsilon'\cdot\mathbf{n})(\epsilon'\cdot \eta^*)}{1-\mathbf{k}'\cdot\mathbf{n}}\biggr]^*,
  \label{eq:overlap}
\end{equation}
in which $\theta$ is the angle between $\mathbf{k}$ and $\mathbf{k}'$, and with $y=\sin(\theta/2)=\sqrt{-t}/2\omega$ we find
\begin{equation}
  \frac{2}{\pi}\int d\nu\,\nu\,\Imag F
  =\frac{\alpha\,\kappa^2}{8\pi^2m\sqrt{-t}}\int_0^\infty dy\,\frac{I(\theta)}{\cos^4(\theta/2)} .
  \label{eq:chargeleft}
\end{equation}
The overlap can be found in closed form,
\begin{equation}
  \frac{I(\theta)}{\cos^4(\theta/2)}=\frac{2\pi}{3}\,\frac{2y^6-3y^4+6y^2-5-3(1+y^4)\ln y^2}{(1-y^2)^4},
  \label{eq:closed}
\end{equation}
regular at $y=1$, where the numerator vanishes as strongly as the denominator. Its integral over $y$ is $3\pi^3/8$, and this is the value the relation
asks for. The angle is real only for $y<1$, that is for $\omega>\sqrt{-t}/2$, and these energies supply $0.74$ of the integral. The
rest comes from lower energies, at which no real angle has this $t$ and the overlap is continued by Eq.~\eqref{eq:closed}. It
cannot be left out. For a charge of finite mass there are corrections of relative order
$\sqrt{-t}/m$, and with them comes the infrared logarithm of soft photons. We have not worked out the relation in that case. It needs a regulator.

\section{When the matter itself grows like \texorpdfstring{$\nu^2$}{nu squared}}
\label{sec:matter}

The assumption \eqref{eq:H2} can fail, and the simplest failure shows what it means. Give a free scalar a
coupling to the Ricci tensor, $c\,R^{\mu\nu}\partial_\mu\Phi^\dagger\partial_\nu\Phi$, with $c$ normalized
so that the form factor is $A(t)=1-ct$. A free particle absorbs nothing, so the left side of \eqref{eq:S}
vanishes, while the right side is $-\kappa^2c/4$. With no absorption the difference $F-F_B$ has no singularity in $\nu$, and since no graph here grows
faster than $\nu^2$ it vanishes. The growth \eqref{eq:hard} of the exchange graph is then cancelled by the matter part, which
has the fixed pole $a(t)=-\kappa^2c/4$ and takes the whole right side of Eq.~\eqref{eq:a}. The reason is that the Ricci tensor vanishes for free gravitons, so that the coupling can have no
effect on their scattering. What it adds to the form factor it takes away again through a term in which both gravitons meet the
particle at one point, and a new choice of the metric, shifted by terms of the form
$\partial_\mu\Phi^\dagger\partial_\nu\Phi$, removes the two
together. The assumption is therefore in part a choice of stress tensor: \eqref{eq:S} holds for the stress tensor whose response to two gravitons does not grow like
$\nu^2$, and for this particle that stress tensor has $A=1$.

The same happens when the graviton can turn into a massive particle of spin two, of mass $M_2$, that couples to the
target. The form factor gains a term proportional to $t/(M_2^2-t)$, there is
again no absorption at tree level, and by the same reasoning the matter part has a fixed pole that takes
the whole right side. If instead the particle of spin two lies on a trajectory that stays below $J=2$ for all
$t\le0$, and no fixed pole remains beside the trajectory, \eqref{eq:S} is restored.

\section{The particle's share of the pole}
\label{sec:budget}

Up to now the hard end has been the exchange of a single graviton, at however high an energy. In nature something else must
take its place there, and it is fair to ask what becomes of the relation. We stay at first order in $G$ and
suppose that the whole amplitude then grows more slowly than $\nu^2$ at every $t<0$, as it does in string theory at tree
level. There is no longer a hard end at which the pole could stand, $\nu^2F\to0$, and the steps of
Section~\ref{sec:absorption} give
\begin{equation}
  \frac{2}{\pi}\int_{\nu_{\rm th}}^{\infty}d\nu\,\nu\,\Imag F(\nu,t)=-\frac{\kappa^2}{4t}=\frac{8\pi G}{|t|} .
  \label{eq:pole}
\end{equation}
All the absorption together is the graviton pole~\cite{Alberte2022}. H\"aring and Zhiboedov~\cite{HaringZhiboedov2024} asked which energies supply it, and found that they grow without limit as
$t\to0$. At tree level in string theory the excited states of the string supply it. Beyond the first order in $G$, in more than four
dimensions, it is supplied by the elastic deflection of one body by the other at a large distance. In four dimensions it is not
known what takes the place of the dispersion relation.

What part of the pole belongs to the particle? Let there be a range of energies, around $\nu=L$, in which the particle has finished absorbing and the
exchange of a single graviton still describes the scattering. On the circle $|\nu|=L$ the amplitude then has the form
\eqref{eq:hard}, and the integral divides there, as in the finite-energy sum rule of Noumi and
Tokuda~\cite{NoumiTokuda2023}:
\begin{equation}
  \frac{2}{\pi}\int_{\nu_{\rm th}}^{L}d\nu\,\nu\,\Imag F=\frac{8\pi G}{|t|}\,\bigl[1-A(t)\bigr],\qquad
  \frac{2}{\pi}\int_{L}^{\infty}d\nu\,\nu\,\Imag F=\frac{8\pi G}{|t|}\,A(t) .
  \label{eq:shares}
\end{equation}
 Of the pole at momentum transfer $t$ the particle supplies the fraction $1-A(t)$, and whatever makes gravity at high
energy supplies the fraction $A(t)$. For a composite particle, whose form factor falls to zero, that is little once the
momentum transfer has resolved the particle. The division is in error by what the particle still absorbs above $L$, which in the
scalar theory falls as $1/L^2$, and by what the change in gravity contributes below it.

As $t\to0$ the shares are reversed. The particle contributes the finite amount $8\pi G\,A'(0)$, if its form factor has a slope, and the
pole comes entirely from above $L$, as it must, since no finite range of energies can produce a
pole~\cite{HaringZhiboedov2024}. The forward rule \eqref{eq:forward} therefore counts the absorption only up to the energies at which
gravity itself changes. If the graviton lies on a Regge trajectory $2+\alpha't$, for example, the cross-section beyond
them rises as $4\pi^2G\alpha'\nu$, and the integral of $\sigma/\omega^2$ diverges. At $t<0$ the count can be completed, and what the
particle has not absorbed is left for gravity. Whether the pole is shared in the same way when there is no gap between
the particle's own energies and those of gravity, we do not know.

\appendix
\section{The two sides in the scalar and the Yukawa theory}
\label{app:theories}

In the scalar theory the graviton, of polarization tensor
$\epsilon^\mu\epsilon^\nu$, is absorbed in $\text{graviton}(k)+\Phi(p)\to\Phi(p_1)+\phi(q)$. In the gauge
$\epsilon\cdot p=0$ the graph in which the graviton meets the incoming $\Phi$ vanishes, and the amplitude is
\begin{equation}
  \mathcal{A}=-\kappa g\,(\epsilon\cdot p_1)^2\Bigl[\frac{1}{2p_1\cdot k}+\frac{1}{2q\cdot k}\Bigr].
  \label{eq:tree}
\end{equation}
In the centre-of-mass frame it depends on the direction of $p_1$ as a function of helicity two about $k$,
and we expand it in spherical harmonics, $\mathcal{A}=\sum_Jc_J(s)\,Y_{J2}$. Unitarity gives $\Imag M$ as
half the integral over the two-particle phase space of $\mathcal{A}$ for the incoming graviton times the
conjugate of $\mathcal{A}$ for the outgoing one, which is the same function turned through the scattering
angle $\theta$. Since the rotation function is
$d^J_{22}(\theta)=\cos^4(\theta/2)\,P^{(0,4)}_{J-2}(\cos\theta)$, with $P^{(0,4)}_n$ a Jacobi polynomial, the
kinematic factor of Eq.~\eqref{eq:F} cancels and
\begin{equation}
  \Imag F(\nu,t)=\frac{|\mathbf{p}_1|}{32\pi^2\sqrt{s}\,(s-m^2)^4}\sum_{J\ge2}c_J(s)^2\,
  P^{(0,4)}_{J-2}(z),\qquad z=1+\frac{2st}{(s-m^2)^2}.
  \label{eq:pw}
\end{equation}
Each term is a polynomial in $t$, and the series defines $\Imag F$ also where $z<-1$ and the angle is not
real. In the Yukawa theory the corresponding reaction is $\text{graviton}+\psi\to\psi+\phi$.

For the right side, the two triangle graphs of the scalar theory give
\begin{multline}
  A(t)-1=\frac{g^2}{16\pi^2}\int_0^1\!dx\int_0^1\!dy\,\biggl\{x^2(1-x)\Bigl[\frac{1}{\mathcal{D}-(1-x)^2y(1-y)\,t}
  -\frac{1}{\mathcal{D}}\Bigr]\\
  +(1-x)^2x\,\Bigl[\frac{1}{\mathcal{D}-x^2y(1-y)\,t}-\frac{1}{\mathcal{D}}\Bigr]\biggr\},
  \qquad\mathcal{D}=(1-x)^2m^2+x\mu^2 ,
  \label{eq:triangle}
\end{multline}
the first term from the graviton on the $\Phi$ and the second from the graviton on the $\phi$. Its
derivative at $t=0$ is Eq.~\eqref{eq:slope}. In the Yukawa theory we evaluate the two triangles for $A$
and $B$ numerically, and the slope is
\begin{equation}
  A'(0)=\frac{g^2}{96\pi^2}\int_0^1dx\,x(1-x)^2\Bigl[\frac{(1+x)^2m^2}{\mathcal{D}^2}+\frac{2}{\mathcal{D}}\Bigr].
  \label{eq:yukslope}
\end{equation}

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}rrc@{}}
\toprule
$\mu/m$ & $t/m^2$ & both sides $[\kappa^2g^2/m^4]$\\
\midrule
$0.5$ & $0$ & $7.22612\times10^{-5}$\\
$0.5$ & $-0.5$ & $6.46669\times10^{-5}$\\
$0.5$ & $-1.5$ & $5.46677\times10^{-5}$\\
$1$ & $0$ & $1.43540\times10^{-5}$\\
$1$ & $-2$ & $1.23097\times10^{-5}$\\
$1$ & $-5$ & $1.02996\times10^{-5}$\\
$2$ & $0$ & $2.05375\times10^{-6}$\\
$2$ & $-6$ & $1.67289\times10^{-6}$\\
$2$ & $-15$ & $1.35994\times10^{-6}$\\
\bottomrule
\end{tabular}
\caption{The relation \eqref{eq:S} in the scalar theory at second order in $g$. In every row the absorption integral
and the form factor agree to the digits given.}
\label{tab:values}
\end{table}

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}rrcc@{}}
\toprule
$\mu/m$ & $t/m^2$ & first $[\kappa^2g^2/m^2]$ & second $[\kappa^2g^2/m]$\\
\midrule
$0.5$ & $-0.3$ & $7.95459\times10^{-4}$ & $1.60447\times10^{-3}$\\
$1$ & $-2$ & $2.17995\times10^{-4}$ & $4.17691\times10^{-4}$\\
$2$ & $-5$ & $5.98143\times10^{-5}$ & $9.85077\times10^{-5}$\\
\bottomrule
\end{tabular}
\caption{The two relations \eqref{eq:Shalf} in the Yukawa theory at second order in $g$, with the same agreement.}
\label{tab:yukawa}
\end{table}

\section{The two relations for spin one half}
\label{app:spin}

Write the amplitude without change of the graviton's helicity as $\bar u(p')\,\mathcal{M}\,u(p)$, and let
$K=(k+k')/2$, so that $P\cdot K=\nu/2$ and $K^2=-t/4$. The two parts that we use are
\begin{equation}
  S_1=\frac{\operatorname{Tr}\bigl[(\slashed{p}'+m)\,\mathcal{M}\,(\slashed{p}+m)\,\slashed{K}\bigr]}{(m^4-su)^2},
  \qquad
  S_2=\frac{\operatorname{Tr}\bigl[(\slashed{p}'+m)\,\mathcal{M}\,(\slashed{p}+m)\bigr]}{(m^4-su)^2},
  \label{eq:traces}
\end{equation}
of which the first is odd in $\nu$ and the second even. The third, with the matrix
$\gamma_5\slashed{K}$, drops out of both traces. At the hard end the exchanged graviton meets the
vertex \eqref{eq:ffhalf} contracted twice with $K$. By Gordon's identity the tensor of $B$ then becomes
$(P\cdot K)\,[\slashed{K}-P\cdot K/m]$, and the exchange graph tends to
\begin{equation}
  \mathcal{M}_{\rm ex}\;\to\;-\frac{\kappa^2\nu}{4t}\Bigl[(A+B)\,\slashed{K}-\frac{B\,\nu}{2m}\Bigr].
\end{equation}
Taking the traces, of which the leading one is
$\operatorname{Tr}[(\slashed{p}'+m)\slashed{K}(\slashed{p}+m)\slashed{K}]=2\nu^2-t^2/2$, we find
\begin{equation}
  \nu\,S_1\;\to\;-\frac{\kappa^2A(t)}{2t},\qquad
  \nu^2S_2\;\to\;-\frac{\kappa^2m}{t}\Bigl[A(t)+\frac{t\,B(t)}{4m^2}\Bigr].
\end{equation}
In $S_1$ the form factor $B$ has cancelled at the leading power. The soft end is the same with $A=1$ and
$B=0$, since the pole terms contain the form factors at $t=0$, where $B$ vanishes. The dispersion relation
for $S_2$ is Eq.~\eqref{eq:disp}, and the one for $S_1$ has $\nu$ in place of $\nu'$ in the numerator.
Multiplying the relation for $S_2$ by $\nu^2$ and that for $S_1$ by $\nu$, and letting $\nu$ go to infinity, we obtain
Eqs.~\eqref{eq:Shalf}.

% =============================================================================
% Backmatter: References
% =============================================================================


\begin{thebibliography}{99}

\bibitem{Alberte2022}
L.~Alberte, C.~de~Rham, S.~Jaitly, and A.~J.~Tolley,
\textit{Reverse bootstrapping: IR lessons for UV physics},
Phys.\ Rev.\ Lett.\ \textbf{128}, 051602 (2022).
\href{https://doi.org/10.1103/PhysRevLett.128.051602}{doi:10.1103/PhysRevLett.128.051602}

\bibitem{NoumiTokuda2021}
T.~Noumi and J.~Tokuda,
\textit{Gravitational positivity bounds on scalar potentials},
Phys.\ Rev.\ D \textbf{104}, 066022 (2021).
\href{https://doi.org/10.1103/PhysRevD.104.066022}{doi:10.1103/PhysRevD.104.066022}

\bibitem{CaronHuotTokuda2024}
S.~Caron-Huot and J.~Tokuda,
\textit{String loops and gravitational positivity bounds: imprint of light particles at high energies},
J.\ High Energy Phys.\ \textbf{11}, 055 (2024).
\href{https://doi.org/10.1007/JHEP11(2024)055}{doi:10.1007/JHEP11(2024)055}

\bibitem{Loc2025}
T.~Q.~Loc,
\textit{Exploring amplitude criteria for weak gravity in electroweak theory},
\href{https://arxiv.org/abs/2505.01497}{arXiv:2505.01497} (2025).

\bibitem{Mohsenvand2026fronts}
M.~Mohsenvand,
\textit{Absorption of impulsive gravitational fronts by matter and by black holes},
\href{https://arxiv.org/abs/2612.16383}{arXiv:2612.16383} (2026).

\bibitem{HaringZhiboedov2024}
K.~H\"aring and A.~Zhiboedov,
\textit{What is the graviton pole made of?},
\href{https://arxiv.org/abs/2410.21499}{arXiv:2410.21499} (2024).

\bibitem{GrossJackiw1968}
D.~J.~Gross and R.~Jackiw,
\textit{Low-energy theorem for graviton scattering},
Phys.\ Rev.\ \textbf{166}, 1287 (1968).
\href{https://doi.org/10.1103/PhysRev.166.1287}{doi:10.1103/PhysRev.166.1287}

\bibitem{CabibboRadicati1966}
N.~Cabibbo and L.~A.~Radicati,
\textit{Sum rule for the isovector magnetic moment of the nucleon},
Phys.\ Lett.\ \textbf{19}, 697 (1966).
\href{https://doi.org/10.1016/0031-9163(66)90448-3}{doi:10.1016/0031-9163(66)90448-3}

\bibitem{GenzKatz1971}
H.~Genz and J.~Katz,
\textit{Use of equal time commutators involving the symmetric energy-momentum tensor for the derivation of sum rules},
Nucl.\ Phys.\ B \textbf{34}, 429 (1971).
\href{https://doi.org/10.1016/0550-3213(71)90338-5}{doi:10.1016/0550-3213(71)90338-5}

\bibitem{GattoSartori1973}
R.~Gatto and G.~Sartori,
\textit{Light-cone commutators of stress-tensor components},
Nucl.\ Phys.\ B \textbf{54}, 117 (1973).
\href{https://doi.org/10.1016/0550-3213(73)90069-2}{doi:10.1016/0550-3213(73)90069-2}

\bibitem{FreeseMiller2021}
A.~Freese and G.~A.~Miller,
\textit{Forces within hadrons on the light front},
Phys.\ Rev.\ D \textbf{103}, 094023 (2021).
\href{https://doi.org/10.1103/PhysRevD.103.094023}{doi:10.1103/PhysRevD.103.094023}

\bibitem{Faulkner2016}
T.~Faulkner, R.~G.~Leigh, O.~Parrikar, and H.~Wang,
\textit{Modular Hamiltonians for deformed half-spaces and the averaged null energy condition},
J.\ High Energy Phys.\ \textbf{09}, 038 (2016).
\href{https://doi.org/10.1007/JHEP09(2016)038}{doi:10.1007/JHEP09(2016)038}

\bibitem{Hartman2017}
T.~Hartman, S.~Kundu, and A.~Tajdini,
\textit{Averaged null energy condition from causality},
J.\ High Energy Phys.\ \textbf{07}, 066 (2017).
\href{https://doi.org/10.1007/JHEP07(2017)066}{doi:10.1007/JHEP07(2017)066}

\bibitem{Donoghue2002}
J.~F.~Donoghue, B.~R.~Holstein, B.~Garbrecht, and T.~Konstandin,
\textit{Quantum corrections to the Reissner--Nordstr\"om and Kerr--Newman metrics},
Phys.\ Lett.\ B \textbf{529}, 132 (2002).
\href{https://doi.org/10.1016/S0370-2693(02)01246-7}{doi:10.1016/S0370-2693(02)01246-7}

\bibitem{NoumiTokuda2023}
T.~Noumi and J.~Tokuda,
\textit{Finite energy sum rules for gravitational Regge amplitudes},
J.\ High Energy Phys.\ \textbf{06}, 032 (2023).
\href{https://doi.org/10.1007/JHEP06(2023)032}{doi:10.1007/JHEP06(2023)032}

\end{thebibliography}
\end{document}